\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype}
\usepackage{xcolor,tikz}
\usepackage[bookmarksnumbered=true]{hyperref}
\definecolor{ink}{RGB}{23,61,83}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink,
 pdftitle={Unboundedly many transitions between amplification and suppression in the Moran process},
 pdfauthor={},pdfkeywords={Moran process, evolutionary graphs, fixation probability, clique-wheels}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\calL}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\fix}{\operatorname{fix}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\begin{document}
\begin{center}
{\LARGE\bfseries Unboundedly many transitions between\\[4pt]
amplification and suppression in the Moran process\par}
\end{center}

\begin{abstract}
For the birth--death Moran process on an undirected graph, a change in mutant fitness can reverse the sign of the difference between the fixation probabilities on the graph and on the complete graph. We prove that for every open interval containing $7/6$ and every sufficiently large $n$, some connected simple unweighted undirected graph of order $n$ exhibits at least $c n^{1/3}$ such reversals in the interval. The construction joins generalized clique-wheels to a star. For a clique of order $N$ matched to a cycle of order $\alpha N$ with a fixed rational $0<\alpha\le1$, the limiting fixation probability from the clique is positive precisely when $r>4/(4-\alpha)$. This corrects a numerical prediction of Choi and Yu. For each such $\alpha<1/5$, the limiting fixation probability under uniform initialization exceeds the complete-graph value at all sufficiently high fitnesses. A uniform expansion near the threshold allows us to combine a growing number of wheels while controlling the signs of the resulting fixation differences.
\end{abstract}

\section{Introduction}\label{intro}

A population structure can favour the spread of a beneficial mutation at one fitness and hinder it at another. How often can these effects alternate on a single graph? Even for small graphs, two closely spaced reversals can escape detection between consecutive sampled fitness values.

Let $G$ be a finite connected simple undirected unweighted graph of order $n\ge2$. Each vertex is occupied by a mutant of fitness $r$ or a resident of fitness $1$. At each step a vertex is chosen with probability proportional to fitness and its offspring replaces a uniformly chosen neighbour. The initial state consists of one mutant placed uniformly at random. Write $\rho_G(r)$ for the probability of reaching the all-mutant state. We consider $r>1$ and put
\[
 b(r)=1-r^{-1},\qquad b_n(r)=\frac{b(r)}{1-r^{-n}},\qquad
 f_G(r)=\rho_G(r)-b_n(r).
\]
On a regular graph, conditional on a change, the mutant count increases or decreases in the ratio $r:1$. Its probability of reaching $n$ before zero from count $i$ is $(1-r^{-i})/(1-r^{-n})$, as follows by substitution in the first-step recurrence. This gives $b_n(r)$ from one mutant, in particular on the complete graph. This is the undirected regular case of the isothermal theorem \cite{Lieberman2005}.

We say that $G$ amplifies at $r$ if $f_G(r)>0$ and suppresses at $r$ if $f_G(r)<0$. A \emph{transition} is a point at which $f_G$ changes sign. For an interval $\mathcal I$ let $T_{\mathcal I}(G)$ count the distinct transitions in $\mathcal I\cap(1,\infty)$, and write
\[
 T(G)=T_{(1,\infty)}(G),\qquad M(n)=\max_{|V(G)|=n} T(G).
\]
These counts are finite. From each mixed configuration there is a positive-probability sequence of at most $n-1$ copies leading to consensus. Finiteness of the state space gives a geometric tail bound on the absorption time for each fixed $G,r$. Thus the first-step system on mixed states is nonsingular. Its entries are rational in $r$, so $f_G$ is rational with no poles on $(1,\infty)$. An identically zero difference has no transitions.

\begin{theorem}\label{thm}
For every open interval $\mathcal I$ containing $7/6$ there are $c_{\mathcal I}>0$ and $n_{\mathcal I}$ such that for each $n\ge n_{\mathcal I}$ there exists a connected simple undirected unweighted graph $G$ of order $n$ satisfying
\[
                   T_{\mathcal I}(G)\ge c_{\mathcal I}n^{1/3}.
\]
In particular $M(n)=\Omega(n^{1/3})$ and $\sup_G T(G)=\infty$.
\end{theorem}

\subsection{Earlier work}
The small-graph database of Alcalde Cuesta, Gonz\'alez Sequeiros, Lozano Rojo and Vigara Benito \cite{Database2017} and the study of suppressors in \cite{Cuesta2017} preceded a systematic investigation of transitions by Alcalde Cuesta, Gonz\'alez Sequeiros and Lozano Rojo \cite{regimes}. Their Table~1 reports three graphs of order eight and 49 of order nine with two transitions, and 19 of order ten with three. The calculations through order seven were symbolic. For the larger orders the authors explicitly allow for additional transitions missed by numerical sampling. Their discussion asks which structural features give rise to multiple transitions. Theorem~\ref{thm} gives one mechanism and a quantitative answer to the resulting extremal question.

M\"oller, Hindersin and Traulsen \cite[Fig.~4]{Moeller2019} studied the change from suppression to amplification in detour graphs. Allen et al.\ \cite{Allen2020,Allen2021} discuss disconnected ranges of amplification for birth--death updating and the limitations of a weak-selection expansion for detecting them. The asymptotic distinction between disadvantageous, neutral and advantageous mutations in \cite[preprint, Theorem~2]{Goldberg2020} concerns a different comparison. Here the fitness values witnessing both signs can stay a fixed distance above neutrality.

Our local construction builds on the clique-wheel of Mertzios, Nikoletseas, Raptopoulos and Spirakis \cite{Mertzios2013} and its generalization by Choi and Yu \cite{ChoiYu2018}. In the range of their model considered here a cycle of order $\alpha N$ is matched to a subset of a clique of order $N$, where $0<\alpha\le1$. Proposition~\ref{isolated} determines the limiting fixation probabilities for this graph, both from the clique and from the cycle. The clique threshold concerns the initial location of the mutant. The limiting fixation difference for a uniform start is still negative there. Corollary~\ref{wheel-sign} treats the fully matched case and shows that wheels with small $\alpha$ can amplify at high fitness.

There are precedents for both the star and the attachment rule. Exact martingale calculations and star asymptotics appear in \cite{Monk2014,Chalub2016}. The Metastar of Pavlogiannis et al.\ \cite[Fig.~3 and Theorem~1]{Pavlogiannis2017} joins copies of a fixed graph to a common vertex. Svoboda et al.\ \cite[preprint, Fig.~3 and Theorem~3]{Svoboda2024} use a low-weight edge to combine two populations for simultaneous amplification under two update rules. We use single unweighted edges to attach wheels with different sizes and matching fractions to the centre of a star.

\subsection{Idea of the proof}
The matching fraction determines a threshold $t=4/(4-\alpha)$. Below $t$ a small mutant population in the clique typically disappears before it can seed the cycle. Just above $t$ its survival probability grows to first order in $r-t$. A mutant starting on the cycle can also seed the clique before its descendants on the cycle disappear. Accounting for both possibilities produces a continuous response with a positive jump in slope at $t$ and strictly negative second derivative just to its right, locally around $7/6$.

We place thresholds on a grid of spacing $h$ and choose the clique sizes recursively. The slope jumps restore a common negative level at successive grid points. Between them, concavity creates a positive excess of order $h^2$. The clique sizes must be integers, and the number of attached wheels grows with $n$. A pointwise limit for each wheel would therefore be insufficient. Proposition~\ref{prop} isolates a correction proportional to $|r-t|^{-1}$ in the sum over starting vertices. We incorporate the resulting harmonic sum into the interpolation before rounding the sizes. The remaining error permits $h$ of order $n^{-1/3}$.

Section~\ref{wheel} establishes the isolated result. Sections~\ref{construction} and~\ref{interpolation} give the construction and deduce Theorem~\ref{thm} from Proposition~\ref{prop}. Sections~\ref{clique}--\ref{end} prove that proposition.

\section{An isolated generalized clique-wheel}\label{wheel}

\subsection{Probabilistic preliminaries}
Write $\Prb_S$ for the law from a mutant set $S$, using a vertex subscript for a singleton. Denote fixation and extinction by $\fix$ and $\ext$. Whenever the ambient graph is understood, write $\rho_v=\Prb_v(\fix)$.

We use independent directed copy clocks. A vertex of degree $d$ sends a copy along each incident edge at rate $1/d$ if resident and $r/d$ if mutant. At each such copy time the distribution of the ordered pair of vertices is that of the discrete process, including copies between individuals of the same type. Equivalently, use base arrows of rate $1/d$ and additional arrows of rate $(r-1)/d$ effective only for mutant sources. Under common arrows, inclusion of mutant sets is preserved.

For a function $F$ on states put $\calL F(s)=\sum_{s'}q(s,s')[F(s')-F(s)]$, with $q(s,s')$ the transition rates. We use the identity
\begin{equation}\label{dynkin}
 \E F(X_\tau)-\E F(X_0)=\E\int_0^\tau \calL F(X_u)\dd u .
\end{equation}
For a finite chain, conditioning on the current state gives conditional mean increment $\calL F\,\Delta u+O((\Delta u)^2)$ over time $\Delta u$, since the probability of two or more jumps is $O((\Delta u)^2)$. Summing over partitions and letting the mesh tend to zero shows that $F(X_t)-\int_0^t\calL F(X_u)\dd u$ is a martingale. Stop first at $\tau\wedge t$ and then use dominated convergence for $\E\tau<\infty$. The stopping times used below for the finite population are bounded by absorption or by an integrable auxiliary hitting time. An arrow used as a stopping event may be sent to a separate absorbing state. In particular, if a payoff $h$ is paid only on a specified class of exits, its expectation is the expected integral up to $\tau$ of $\sum_{s'}q_{\mathrm{exit}}(X_u,s')h(s')$, summed over the corresponding destinations. Apply \eqref{dynkin} to the function zero before exit and equal to the payoff at exit.

For graph degrees $d_v$, set $H(S)=\sum_{v\in S}1/d_v$ and $d_*=\min_v d_v$. We use the harmonic-volume bound of Giakkoupis \cite[Lemma~6]{Giakkoupis2016}. For completeness, we include the supermartingale proof from \cite[preprint, Theorem~12 and Lemma~15]{Goldberg2020}. For any initial mutant set $S$,
\begin{equation}\label{thermal}
 \Prb_S(\fix)\ge\frac{1-r^{-d_* H(S)}}{1-r^{-d_* H(V(G))}},
 \qquad \Prb_S(\ext)\le r^{-d_*H(S)}\le r^{-H(S)} .
\end{equation}
Indeed, for a mutant--resident edge with endpoint degrees $u,v$, respectively, the relative drift of $r^{-d_*H(S)}$ multiplied by $uv$ is
\[
 u(r^{d_*/u}-1)-rv(1-r^{-d_*/v})\le d_*(r-1)-d_*(r-1)=0
\]
by convexity of $r^x$ on $[0,1]$ and $[-1,0]$. Sum over the cut edges and stop at absorption.

\subsection{The threshold and the limiting response}
Let $W_{N,\alpha}$ consist of a clique $V$ of order $N$ and a cycle $U$ of order $\alpha N\ge3$ with a matching from $U$ onto a subset of $V$. The parameter $0<\alpha\le1$ is rational, and limits with $\alpha$ fixed are through integers $N$ for which $\alpha N$ is integral. All parameter formulas and auxiliary laws below are also defined for real $0<\alpha\le1$, with integrality required only for the graphs. Unmatched and matched clique vertices have types $0$ and $1$ respectively. Put
\[
 \pi=(1-\alpha,\alpha),\qquad (d_0,d_1)=(1,4/3),\qquad
 \Phi(y)=r\sum_{i=0}^1\frac{\pi_i}{d_i+y}.
\]
The $d_i$ are limiting loss rates in a resident environment. A matched vertex receives an extra rate $1/3$ from its cycle partner. Since $\Phi$ decreases strictly to zero and $\Phi(0)=r/t$, the quantities
\begin{equation}\label{threshold}
 t=\left(\sum_i \frac{\pi_i}{d_i}\right)^{-1}=\frac4{4-\alpha},
 \qquad \alpha(t)=4(1-1/t)
\end{equation}
determine a unique choice of $z=z(r,t)$ by the rule
\begin{equation}\label{root}
 z=0\quad(r\le t),\qquad z>0,\quad\Phi(z)=1\quad(r>t).
\end{equation}
Write $q_i(y)=d_i/(d_i+y)$, $q_i=q_i(z)$, and $Q_y(x)=\prod_i q_i(y)^{x_i}$, with $Q=Q_z$. Then $\sum_i\pi_i(1-q_i)=z/r$ by \eqref{root}. The same scalar equation and product form occur in a model with heterogeneous reproductive fitness \cite[Appendix~A, (A~7)--(A~11)]{Kaveh2019}. In that notation set $p_i=\pi_i$, $\bar b=1$, $a_i=r/d_i$ and $1-\bar\gamma^*=z/r$. We shall establish the approximation for the present graph directly.

\paragraph{An auxiliary interval process.}
A single mutant on the cycle can send several offspring to the same clique vertex. The following process records whether that partner is already mutant. It describes the paths on which a reference mutant interval disappears, which accounts for the reversed bias in its rates.

Start with a single occupied site on $\mathbb Z$. An occupied interval grows at each end at rate $1/3$ and shrinks at each end at rate $r/3$, stopping when empty at time $T$. At size one the two shrinkage rates add. Write $Z_i(u)$ for the occupation indicators. Independently conditional on this path, give every visited site a two-state process $Y_i$ initially zero, with rates
\begin{equation}\label{paired}
 0\longrightarrow1\text{ at rate }r Z_i/3,\qquad
 1\longrightarrow0\text{ at rate }1+(1-Z_i)/3 .
\end{equation}
Continue after $T$ with all $Z_i=0$. Define
\[
 A_{\rm occ}=\int_0^\infty\sum_i Y_i(u)\dd u,\qquad
 M_1(r)=\E_r A_{\rm occ},\qquad
 R_1(z,r)=1-\E_r\exp(-z A_{\rm occ}).
\]
The subscript on $\E_r$ indicates that the experiment depends on $r$.

The number $J_*$ of interval jumps and $T$ have exponential tails uniformly on any compact subinterval of $(1,\infty)$. Indeed a path still alive after $j$ jumps must have at least $j/2$ upward moves in $j$ independent trials of success probability $1/(1+r)$. Applying Markov's inequality to $r^{U_j}$, where $U_j$ is the number of successes in these trials, gives
\[
 \Prb_r(J_*>j)\le \left(\frac{2\sqrt r}{1+r}\right)^j .
\]
For the interval length $i>0$ the generator applied to $r^{i/2}$ equals $-\theta(r) r^{i/2}$, where $\theta(r)=2(\sqrt r-1)^2/3$. Thus
\[
 \E_r \exp(\theta(r)T)\le \sqrt r .
\]
Indeed, stop the product of $r^{i/2}$ and $\exp(\theta(r)u)$ at extinction, an upper length cutoff and a time cutoff. Its drift is zero. Remove both cutoffs by Fatou's lemma, using the almost sure finiteness of $J_*$ and $T$. At most $J_*+1$ sites are visited and after $T$ the remaining lifetimes have rate $4/3$. The occupation integral before $T$ is bounded by $(1+J_*)T$ and the part after $T$ is bounded in law, conditionally on the history, by a sum of $1+J_*$ such lifetimes. Thus $A_{\rm occ}$ has moments of every fixed order, uniformly.

Both $M_1$ and $R_1$ are smooth, the latter up to $z=0$ from $z\ge0$. In fact the joint path density up to $T$ for the interval and the visited two-state processes has $r$-dependence of the form $r^b\exp(-r H_*)$, where $b$ counts shrinkages and activations and $H_*$ is the integrated coefficient of the rates proportional to $r$. We have $H_*\le C(1+J_*)T$, and given the interval path the number of activations is dominated by a Poisson variable of mean $C(1+J_*)T$. Thus each fixed derivative of the density is bounded by the density times a polynomial in $b,H_*$. Derivatives in $z$ cost only powers of $A_{\rm occ}$. Truncate the jump counts, times and occupation integral at a parameter-independent bound. On each truncation there are finitely many jump sequences with bounded time coordinates. For any fixed derivative the integral of its absolute value on the discarded set tends uniformly to zero by Cauchy--Schwarz and the preceding moment bounds. This justifies all the differentiations used below, including right derivatives at $z=0$.

\begin{proposition}[Isolated clique-wheel]\label{isolated}
Fix $0<\alpha\le1$ as above and $r>1$. On $W_{N,\alpha}$, starting with fixed feasible numbers $x_0,x_1$ of clique mutants of the two types and no others (so $x_0=0$ when $\alpha=1$), the extinction probability tends to $Q(x)$ uniformly in the choice of the initial vertices. Averaged over clique singletons, the limiting fixation probability is $z/r$. From a single mutant on the cycle, the fixation probability tends to $b(r)+R_1(z,r)/r$. Consequently, with uniform initialization,
\begin{equation}\label{iso:limit}
 P_\alpha(r):=\lim_{N\to\infty}\rho_{W_{N,\alpha}}(r)
 =\frac{z+\alpha\{r-1+R_1(z,r)\}}{r(1+\alpha)}.
\end{equation}
In particular the limiting ratio $P_\alpha(r)/b(r)$ equals $\alpha/(1+\alpha)$ for $1<r\le t$ and is strictly greater than this value for $r>t$.
\end{proposition}

\paragraph{Comparison with the numerical prediction.}
In the notation of Choi and Yu \cite[preprint, \S\S2 and 3.1, Fig.~1]{ChoiYu2018}, the evenly distributed edges in $G_w(N,k)$ give this matching for $k=\alpha\le1$. Their Monte Carlo study proposes the boundary $1+\alpha/3$ for the plateau in the fixation ratio. The two boundaries differ by
\[
 1+\frac{\alpha}{3}-t=\frac{\alpha(1-\alpha)}{3(4-\alpha)}.
\]
For every $0<\alpha<1$ the limiting ratio already exceeds the predicted plateau throughout $t<r<1+\alpha/3$. For example, if $\alpha=4/7$ and $r=33/28$, then $7/6<r<25/21$ and $z=(\sqrt{9793}-97)/168$. Dropping the nonnegative $R_1$ in \eqref{iso:limit} gives
\[
 \frac{P_{4/7}(33/28)}{b(33/28)}
 \ge \frac4{11}+\frac{7(\sqrt{9793}-97)}{330}>0.405,
\]
whereas the predicted ratio is $4/11$. This corrects a numerical extrapolation. At the plateau endpoint the limiting fixation difference is still strictly negative.

\subsection{Proof of Proposition~\ref{isolated} for clique starts}\label{iso-clique}
Let $x_i$ be the current clique counts, $m=x_0+x_1$ and $\ell$ the cycle count. For changes in the clique, first hold all cycle sources resident and denote the resulting drift by $\calL_f$. Let $S_M,S_R$ sum reciprocal degrees over mutant and resident clique vertices, respectively. The gain and loss rates of type $i$ are
\[
 b_i=r(N\pi_i-x_i)S_M,\qquad e_i=x_iS_R+\ind_{\{i=1\}}x_1/3.
\]
Since $S_M=m/N+O(m/N^2)$ and $S_R=(N-m)/N+O(1/N)$, for fixed $y>0$ we have
\begin{align}
 \frac{\calL_f Q_y}{Q_y}
 &=\sum_i\{b_i(q_i(y)-1)+e_i(q_i(y)^{-1}-1)\}\notag\\
 &=my(1-\Phi(y))+O_y((m^2+m)/N).\label{frozen-product}
\end{align}
Constants here may depend on $r,\alpha$. Replacing a resident cycle source by a mutant can only lower the drift of $Q_y$.

\paragraph{Lower bound on extinction.}
For $y>z$ stop when $m=0$, when $m\ge\eta N$, or at the first mutant copy from the clique to the cycle. Assign value zero to $Q_y$ at this last exit. Up to that exit the cycle is resident, and the additional relative drift is $-rx_1/N$. Since $\Phi(y)<1$, \eqref{frozen-product} gives nonnegative drift for fixed sufficiently small $\eta>0$ and all large $N$. The value at the high exit is at most $\exp(-cN)$ and the low exit is extinction. Thus, from fixed initial counts $x$,
\[
 \Prb_x(\ext)\ge Q_y(x)-\exp(-cN).
\]
Here and below an estimate written with subscript $x$ holds for every initial set with those counts. Let $N\to\infty$ and then $y\downarrow z$. This proves the assertion when $z=0$, including $r=t$.

\paragraph{Upper bound on extinction.}
Suppose $0<y<z$. Now $\Phi(y)>1$ and $\calL Q_y\le0$ for $m\le\eta N$ with $\eta$ small. Above that range $Q_y\le e^{-cN}$ and $\calL Q_y\le Cme^{-cN}$. To control this last error we use the cycle and an extra term depending on the matched count.

Fix $1<a<r$, put $A=a^{-\ell}$ and $\nu=r(1-a^{-1})$. Let $e$ count cycle edges separating types and $h_1$ count matched pairs with both endpoints mutant. The internal increase and decrease rates are $re/3,e/3$. The matching contributes $r(x_1-h_1)/N$ and $(\ell-h_1)/N$, respectively. Hence
\[
 \frac{\calL A}{A}
 =-\frac{e(a-1)(r-a)}{3a}-\frac{\nu x_1}{N}
   +\frac{(a-1)\ell+(\nu-a+1)h_1}{N}
 \le -\frac{\nu x_1}{N}
\]
before $\ell$ reaches $\lceil\sqrt N\rceil$, for large $N$. Indeed $h_1\le\ell$ and $e\ge2$ when $0<\ell<\lceil\sqrt N\rceil<\alpha N$. Also, since $S_R+1/3\le2$ for $N\ge3$,
\[
 \calL x_1\ge r(\alpha N-x_1)m/N-2x_1\ge r\alpha m-(r+2)x_1 .
\]
Set $W=A[Q_y+N^{-1}(1-\epsilon x_1/N)]$. Writing $W=AF$, we have $\calL W=A\calL F+F\calL A$ because no jump changes both counts. Since $F\ge (1-\epsilon)/N$, for $0<\epsilon<\nu/(r+2+\nu)$ and all large $N$,
\[
 \frac{\calL W}{A}\le Cme^{-cN}-\frac{\epsilon r\alpha m}{N^2}
 +\frac{\{\epsilon(r+2)-\nu(1-\epsilon)\}x_1}{N^2}\le0 .
\]
Stop at extinction or the cycle cutoff. This time is bounded by absorption since fixation would require crossing the cutoff. The nonnegative function $W$ is at least one at extinction. After the cutoff, \eqref{thermal} bounds conditional extinction by $r^{-\lceil\sqrt N\rceil}$ since the minimum degree is three. Consequently
\[
 \Prb_x(\ext)\le Q_y(x)+1/N+r^{-\lceil\sqrt N\rceil}.
\]
Let $N\to\infty$ and then $y\uparrow z$. Both comparisons are uniform over initial locations, proving the clique assertion.

\subsection{Reduction of a cycle start to clique starts}\label{reference}
We describe the coupling in some detail since it will also yield the quantitative estimate used later. It applies to an isolated wheel and to a wheel with one edge from an unmatched clique vertex to a resident exterior vertex of degree at least $c_*N$, where $c_*>0$. In the second case all exterior vertices start resident. We count the first outward mutant transmission as a coupling failure. The constants may depend on $c_*$, a positive lower bound on $\alpha$ and a compact range of $r$ in $(1,\infty)$.

\paragraph{A reference cycle.}
Run a reference cycle ignoring all incoming clique copies, started at the same single site. Stop it at zero or $\ell_*=\lceil A_*\log N\rceil$, with $A_*$ large and $\ell_*<|U|-1$. Its mutant interval grows and shrinks at total rates $2r/3$ and $2/3$. Its probability of hitting $\ell_*$ before zero is $b(r)/(1-r^{-\ell_*})$ by the biased walk recurrence.

Let $B$ be this hit event. For comparison, run a lower cycle using the same internal arrows, making each incoming base arrow from the clique impose a resident and ignoring incoming selective arrows. Under this coupling every lower mutant is an actual mutant, and also a reference mutant for as long as the reference cycle is run. Run the lower process to its own hit or extinction and call its hit event $D_{\rm low}$. At count $0<i<\ell_*$, with $e\ge2$ separating edges, its ratio of down to up rates is
\[
 \frac{e/3+i/N}{re/3}\le a_i:=\frac1r(1+3i/(2N)).
\]
Define $F(0)=0$, $F(\ell_*)=1$ and $\Delta_j=F(j+1)-F(j)$ proportional to $\prod_{i=1}^j a_i$ for $0\le j<\ell_*$. At count $i$ the drift is the up rate times $\Delta_i$ minus the down rate times $\Delta_{i-1}$, hence nonnegative in every configuration. This comparison does not require the count itself to be Markov. The lower process hits a boundary in finite mean time, since in each mixed state a sequence of at most $\ell_*$ losses has positive probability. The products are $r^{-j}(1+O(j^2/N))$ uniformly up to $\ell_*$ by taking logarithms. Using $\sum_{j\ge 0}j^2r^{-j}=O(1)$, stopping gives
\[
 \Prb(D_{\rm low})\ge\left(1+\sum_{j=1}^{\ell_*-1}\prod_{i=1}^j a_i\right)^{-1}
 \ge b(r)-O(N^{-1}).
\]
We have $D_{\rm low}\subseteq B$ by inclusion up to the first reference hit or death. At a lower hit, condition on the common arrow history up to that time. Future arrows are independent of this history and at least $\ell_*$ actual mutants have degree three, so actual extinction has conditional probability at most $r^{-\ell_*/3}\le N^{-12}$ by \eqref{thermal}. Hence
\begin{equation}\label{ref-hit}
 \Prb(\ext\cap B)\le \Prb(B)-\Prb(D_{\rm low})+N^{-12}=O(N^{-1}).
\end{equation}

On the branch where the reference interval dies before reaching $\ell_*$, the \emph{unnormalized} path measure up to death is exactly $1/r$ times the auxiliary interval law restricted to paths staying below $\ell_*$. Indeed the holding rates agree, and each dying path has one more shrinkage than growth. For a path with $j$ growths and $j+1$ shrinkages the density ratio is $r^j r^{-(j+1)}$. The choice of endpoint conditional on the direction of a jump is uniform in both laws. The path lifts from the cycle to the line since its length stays below $\ell_*<|U|-1$. For tracking individual visited vertices discard paths with $J_*+1\ge |U|$, of exponentially small probability. The restriction at $\ell_*$ can likewise be discarded in the auxiliary expectations. Indeed hitting $\ell_*$ requires $J_*\ge\ell_*-1$. Choosing $A_*$ large enough makes either discarded probability $O(N^{-24})$. For a bounded payoff the discarded paths therefore contribute $O(N^{-24})$. In Section~\ref{cycle} we also estimate a linear payoff.

\paragraph{The stopped state.}
Let $\zeta$ be the reference stopping time, $X$ the full population process and $p(S)=\Prb_S(\ext)$. First apply the Markov property in the common arrow filtration at $\zeta$. Since $B$ is determined by then,
\[
 \Prb(\ext)=\Prb(\ext\cap B)+\E[\ind_{B^c}p(X_\zeta)] .
\]
We may now condition the second term on the entire stopped reference path. On a dying path ending at time $T$ this only requires the law of $X_T$. In particular we can mark sites using the whole path up to $T$ without conditioning any arrows after $T$. All clocks other than the internal cycle clocks are independent of the stopped reference path.

\paragraph{The ideal clique population.}
On a retained dying path mark the clique partners of all sites visited by the reference interval. In an ideal process their mutant indicators are precisely the $Y_i$ of \eqref{paired}. In the ideal law, conditional on the partner paths, use independent clocks for the following births and deaths. Each occupied partner produces ordinary clique particles at rate $r$, their types drawn with probabilities $\pi_i$. Each ordinary particle independently produces another at rate $r$ with the same type probabilities and dies at rate $d_i$ for its own type $i$. Start with no particles. Until $T$ let $M(u)$ be the number of ordinary particles and $Y(u)=\sum_iY_i(u)$. At time $T$ count the still occupied partners as additional type $1$ particles. Write $x(T)$ for these final counts.

Conditional on the reference path, up to the first discrepancy the total rate of coupling errors between the actual and ideal processes is bounded by
\begin{equation}\label{coupling}
 C(1+J_*+M(u))^2/N.
\end{equation}
Indeed, until disagreement, pair each ordinary particle with an occupied unmarked vertex of the same type. For each kind of transition use the smaller of the real and ideal rates for common jumps and count excess jumps as discrepancies. At a common birth of an ordinary particle choose the actual target according to its conditional distribution among vacant unmarked vertices of the required type. A mutant clique parent sends to ordinary vacant vertices of type $i$ at rate $r\pi_i+O((1+J_*+M)/N)$, as at most $J_*+1$ vertices have been marked and all clique degrees are $N-1$ or $N$. Hits on marked vertices from the clique have total rate $O((1+J_*+M)^2/N)$ when the parent is mutant. The resident clique replacement rate at each occupied vertex is $1+O((1+J_*+M)/N)$. On unmarked matched vertices the cycle partner stays resident and adds $1/3$. On marked vertices the partner gives exactly the two additional rates in \eqref{paired}. Incoming copies capable of making the actual cycle differ from the reference cycle occur at rate at most $C(1+J_*+M)/N$. If there is an exterior edge, include the first outward mutant transmission and incoming resident copies along this edge. Their total rate is $O_{c_*}(1/N)$. Before discrepancy, internal arrows act identically on both cycles, including arrows causing no change.

Let $\kappa$ be the first discrepancy, and continue the ideal process with its own transition rates after a discrepancy. In particular its marginal law is unchanged. Conditional on a retained path $Z$, the rates up to discrepancy are those of a finite process between consecutive reference jumps, since agreement forces $M+Y\le N$. At reference jumps the two cycles use the same arrow. On each intervening time interval apply the exit identity with unit payoff at the first discrepancy, then sum over intervals. This gives
\[
 \Prb(\kappa\le T\mid Z)
 \le \frac C N\E\left[\int_0^T \ind_{\{u<\kappa\}}
        (1+J_*+M(u))^2\dd u\,\middle|\, Z\right].
\]
Only the average over dying paths will be needed. The bound may be large for individual paths. We use the coupling only to evaluate the stopped-state payoff $p(X_T)$, which always lies in $[0,1]$.

\paragraph{The payoff of the ideal process.}
For the ordinary branching process without immigration, $Q$ has zero drift. Indeed the linear rates are $r\pi_i m,d_i x_i$, so the relative drift is $mz(1-\Phi(z))=0$. The process is nonexplosive by comparison with a linear pure birth process, and $Q$ is bounded. Stopping at a finite count and then removing the cutoff by bounded convergence therefore preserves its mean at each fixed time. Conditional on the paths of the interval and its partners up to $T$, immigration is Poisson with intensity $rY(u)$. Each immigrant starts an independent family whose expected contribution to the product at $T$ is $\sum_i\pi_i q_i=1-z/r$. The Poisson generating function therefore gives
\[
 \E[Q(x(T))\mid Z,Y\text{ up to }T]
 =\exp\left(-z\int_0^T Y(u)\dd u\right)q_1^{Y(T)} .
\]
After $T$ each remaining partner has an independent lifetime of rate $d_1$, with Laplace transform $q_1$ at $z$. Averaging proves
\begin{equation}\label{ideal}
                  \E_r Q(x(T))=1-R_1(z,r).
\end{equation}

\paragraph{Completion of Proposition~\ref{isolated}.}
For fixed $r,\alpha$, first bound $J_*$, $T$ and the supremum of the ideal particle count up to $T$ by a fixed number $B_0$. More precisely, on paths with $J_*,T\le B_0$ stop the comparison also at the first time the count exceeds $B_0$. Equation~\eqref{coupling} makes the probability of a discrepancy before these cutoffs $O_{B_0}(N^{-1})$. The probability of exceeding a cutoff tends to zero as $B_0\to\infty$ by the tail bounds and nonexplosion. On agreement, the actual cycle is empty at $T$ and the extinction probability from the remaining bounded clique counts converges uniformly to $Q(x(T))$ by Section~\ref{iso-clique}. The payoffs are bounded by one. Taking $N\to\infty$ and then $B_0\to\infty$, the path factor $1/r$, \eqref{ref-hit} and \eqref{ideal} give limiting extinction $(1-R_1(z,r))/r$ from the cycle.

The limiting fixation probability averaged over clique singletons is $\sum_i\pi_i(1-q_i)=z/r$. Averaging the clique and cycle limits in proportions $1:\alpha$ proves \eqref{iso:limit}. Since $R_1(0,r)=0$ and $R_1(z,r)\ge0$, the ratio assertion follows. \hfill$\square$

\subsection{Suppression and amplification on isolated wheels}
Mertzios et al.\ \cite[\S3.3, Lemma~1 and Theorem~4]{Mertzios2013} proved an asymptotic upper bound $b(r)/2+o(1)$ for the fully matched wheel when $1<r<4/3$ and asked about $r\ge4/3$. For $1<r<4/3$ their upper bound and \eqref{thermal} already give equality in the limit, since each cycle singleton has fixation probability at least $b(r)$ and half the vertices lie on the cycle. Proposition~\ref{isolated} gives $P_1(4/3)=b(4/3)/2$ as well. The comparison above that value and the effect of partial matching are as follows.

\begin{corollary}\label{wheel-sign}
For each fixed $r>1$ the fully matched wheel satisfies $P_1(r)<b(r)$. For each fixed admissible $\alpha$,
\begin{equation}\label{strong}
 P_\alpha(r)-b(r)=
 \frac{\alpha(1-5\alpha)}{45(1+\alpha)r^2}+O_\alpha(r^{-3})
 \qquad(r\to\infty).
\end{equation}
In particular, for $0<\alpha<1/5$ and all sufficiently large fixed $r$, the wheels $W_{N,\alpha}$ amplify at $r$ for all sufficiently large admissible $N$.
\end{corollary}

\begin{proof}
For $r>t$, \eqref{root} gives
\begin{equation}\label{zidentity}
 r-1-z=\frac{\alpha r}{4+3z},\qquad
 P_\alpha(r)-b(r)=\frac{\alpha}{r(1+\alpha)}
                  \left(R_1(z,r)-\frac{r}{4+3z}\right).
\end{equation}
When $\alpha=1$ and $r>4/3$ we have $z=r-4/3$ and $q_1=4/(3r)$. Conditional on the interval path, consider
\[
       q_1^{Y(u)}\exp\left(-z\int_0^u Y(s)\dd s\right).
\]
The contribution to its relative drift at an active site ($Z_i=1$) is $-z/3$ when $Y_i=0$, and $-z/4$ when $Y_i=1$. Indeed the two contributions are $(r/3)(q_1-1)$ and $q_1^{-1}-1-z$, respectively. At inactive sites the contribution is zero, since $d_1(q_1^{-1}-1)=z$. Thus multiplying by $\exp((z/3)\int_0^u |Z(s)|\dd s)$ gives nonnegative drift, where $|Z|$ denotes the interval size. For the fixed path the extra factor is bounded and all partners eventually die. Taking the limit in the conditional expectation gives $\E[\exp(-zA_{\rm occ})\mid Z]\ge\exp(-(z/3)\int_0^T |Z(s)|\dd s)$. Averaging this inequality gives
\[
 1-R_1(z,r)\ge L_1,\qquad
 L_j=\E_{r,j}\exp\left(-\frac z3\int_0^T |Z(s)|\dd s\right),
\]
where the interval starts at size $j$. Its first jump has total rate $2(1+r)/3$ and the initial discount rate is $jz/3$. Hence $(2+2r+jz)L_j=2rL_{j-1}+2L_{j+1}$ for $j\ge1$. Using $L_0=1$, $L_3\ge0$ and $z=r-4/3$ gives
\[
 L_1=\frac{2r+2L_2}{3r+2/3},\qquad
 L_2\ge\frac{2r}{4r-2/3}\frac{2r}{3r+2/3}\ge\frac27>\frac29.
\]
The two factors in the lower bound for $L_2$ are at least $1/2$ and $4/7$, respectively. It follows that $L_1>2/3$, so $R_1(z,r)<1/3=r/(4+3z)$. This proves the first assertion.

For general $\alpha$, let $H_j$ be the expectation of $\exp(-z A_{\rm occ})$ with initial interval size $j$ and all partners initially zero. For $j=1,2$ let $\widetilde H_j$ be the same expectation with one partner in the interval initially occupied. At size two the two choices agree by reflection. The time to the first loss of the initially occupied partner stochastically dominates an exponential of rate $4/3$. This time is a lower bound on $A_{\rm occ}$, so $0\le\widetilde H_j\le q_1$. In particular $H_1=1-R_1(z,r)$. Conditioning on the first event, multiplying rates by three and including the discount $3z$ when one partner is occupied, gives
\begin{align*}
 (3r+2)H_1&=2r+2H_2+r\widetilde H_1,\\
 (4r+2)H_2&=2rH_1+2H_3+2r\widetilde H_2,\\
 (2r+5+3z)\widetilde H_1&=2r q_1+2\widetilde H_2+3H_1 .
\end{align*}
In the last line, death of the interval leaves one occupied partner with residual transform $q_1$. From \eqref{root}, $r-4/3\le z\le r-1$ for large $r$. Hence \eqref{zidentity} gives $z=r-1-\alpha/3+O(r^{-1})$ and $q_1=4/(3r)+O(r^{-2})$. The first two equations, $0\le H_j\le1$ and $\widetilde H_j\le q_1$ give $H_1=2/3+O(r^{-1})$ and $H_2=1/3+O(r^{-1})$. Substitution in the third and then the first gives
\[
 \widetilde H_1=\frac{14}{15r}+O(r^{-2}),\qquad
 H_1=\frac23+\frac4{45r}+O(r^{-2}).
\]
Here the leading numerator in the third equation is $8/3+2=14/3$, and the coefficient of $1/r$ in $H_1$ is $(2/3+14/15-4/3)/3=4/45$. Since $r/(4+3z)=1/3-(1-\alpha)/(9r)+O(r^{-2})$, \eqref{zidentity} proves \eqref{strong}. The final assertion follows from $b_{(1+\alpha)N}(r)\to b(r)$ for fixed $r$.
\end{proof}

Thus the numerical description of all generalized clique-wheels as suppressors in \cite[preprint, \S3.1]{ChoiYu2018} also fails for small matching fractions. In \eqref{strong} the graph-size limit precedes the high-fitness limit. For fixed $\alpha<1/5$, taking one fitness below $t$ and a sufficiently large fixed fitness above $t$ gives opposite signs on the same wheel for every sufficiently large admissible order. The coefficient in \eqref{strong} vanishes at $\alpha=1/5$, so this expansion alone does not decide that boundary case.

\section{The graph and the local expansion}\label{construction}

Our graph has a star with $L$ leaves. Each of $p$ further pieces consists of a clique $V$ of order $N$ and a cycle $U$ of order $\alpha N$. Match the cycle vertices bijectively to a subset of the clique and add a single edge from an \emph{unmatched} clique vertex to the star centre. The integers $N$ and $\alpha N$ vary with the piece. There are no other edges. Figure~\ref{fig:graph} illustrates the attachment for one wheel. We arrange that $L\ge c_*N$ for every piece and some fixed $c_*>0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.14,line cap=round,line join=round,
  vertex/.style={circle,inner sep=0pt,minimum size=4.7pt,draw=ink,fill=ink},
  matched/.style={vertex,fill=white,line width=.8pt},
  cyc/.style={circle,inner sep=0pt,minimum size=5.3pt,fill=teal!85!black}]
\coordinate (h) at (-3.35,0);
\foreach \j/\a in {1/60,2/105,3/150,4/210,5/255,6/300}{
 \path (h) ++(\a:1.2) coordinate (l\j);
 \draw[ink!70] (h)--(l\j);
 \node[vertex] at (l\j) {};
}
\foreach \j in {0,...,6} \coordinate (v\j) at ({180-360*\j/7}:1.30);
\foreach \j in {1,...,6}{
 \foreach \i in {0,...,6}{
  \ifnum\i<\j \draw[ink!55,line width=.4pt] (v\i)--(v\j);\fi
 }
}
\draw[ink,line width=1pt] (h)--(v0) node[midway,above=2pt,font=\footnotesize]{bridge};
\node[vertex,minimum size=6pt] at (h) {};
\foreach \j in {0,1,6} \node[vertex] at (v\j) {};
\foreach \j/\y in {2/1.29,3/.49,4/-.49,5/-1.29}{
 \coordinate (u\j) at (2.48,\y);
 \draw[ink,densely dashed,line width=.7pt] (v\j)--(u\j);
 \node[matched] at (v\j) {};
}
\draw[teal!85!black,line width=.8pt] (u2)--(u3)--(u4)--(u5)
 .. controls (4.15,-1.29) and (4.15,1.29) .. (u2);
\foreach \j in {2,...,5} \node[cyc] at (u\j) {};
\node[font=\small] at (-3.45,-1.76) {star};
\node[font=\small] at (0,-1.76) {clique $K_7$};
\node[font=\small] at (2.96,-1.76) {cycle $C_4$};
\end{tikzpicture}
\caption{A wheel with matching fraction $4/7$ attached to a star. Dashed edges give the matching, and open circles mark the four matched clique vertices. All edges have weight one. The bridge ends at an unmatched vertex.}\label{fig:graph}
\end{figure}

For a starting vertex $v$ in a given wheel, $\rho_v$ now refers to fixation in the entire graph. The centre has degree $L+p$, so the coupling of Section~\ref{reference} applies. We use $\alpha(t)$ from \eqref{threshold}. The limiting response appearing in \eqref{iso:limit} will be denoted by
\begin{equation}\label{response}
 \Psi(r,t)=z(r,t)+\alpha(t)R_1(z(r,t),r).
\end{equation}
Indeed $r(1+\alpha)(P_\alpha-b)=\Psi(r,t)-(r-1)$.

For the remainder of the proof, $J$ is a sufficiently short closed interval about $7/6$, contained in $\mathcal I\cap(1,4/3)$ with $7/6$ in its interior. It can be shortened finitely many times. Bounds are uniform for $r,t\in J$. Constants may change from line to line. We write $\asymp$ for two-sided comparison up to positive constants, and $\gg$ for the corresponding lower bound. In the local estimates assume $L\ge c_*N$, with constants allowed to depend on $c_*$.

\begin{proposition}[Contribution of one piece]\label{prop}
For a sufficiently short $J$, the function \eqref{response} is continuous on $J^2$, vanishes for $r\le t$ and is smooth up to the diagonal from $r\ge t$. Throughout $r\ge t$ in $J^2$, taking right derivatives at equality, it satisfies
\begin{equation}\label{shape}
 1/2<\Psi_r\le C,\qquad -C\le \Psi_{rr}\le-c<0.
\end{equation}
There are smooth functions $C_+(t),C_-(t)$ and a constant $K$ such that, if $\delta=|r-t|$ and $N\delta^2\ge K$, then
\begin{equation}\label{piece}
 r\sum_{v\in V\cup U}(\rho_v-b(r))
 =N\{-(r-1)+\Psi(r,t)\}+\frac{C_\pm(t)}{\delta}
   +O\left(1+\frac1{N\delta^3}\right).
\end{equation}
The sign subscript indicates the sign of $r-t$. The functions are independent of the exterior. For every fixed $c_*>0$ the lower cutoff $K$ and the implicit constant can be chosen uniformly over all the stated graphs with $L\ge c_*N$. The interval $J$ can be chosen independently of $c_*$, as detailed at the end of the proof.
\end{proposition}

We prove Proposition~\ref{prop} in Sections~\ref{clique}--\ref{end}. The next lemma gives the companion estimate for the star. We retain the dependence on the number of attachments.

\begin{lemma}[Star contribution]\label{star}
As $L\to\infty$ with $p=o(L)$, the star, including its centre, contributes $L b(r)+O(p+1)$ to $r\sum_v(\rho_v-b(r))$.
\end{lemma}
\begin{proof}
Put $D_s=L+p$. For $j$ mutant leaves and centre type $e\in\{0,1\}$ consider $q^j s^e$ with $s=1-(q^{-1}-1)/(rD_s)$. When $e=0$, the leaf--centre relative drift is $j[(q^{-1}-1)/D_s+r(s-1)]=0$. When $e=1$ its relative drift is
\[
 \frac{L-j}{D_s}\left(\frac{1-q}{rq s}-r(1-q)\right).
\]
Stop at $j=\lceil L/2\rceil$ or loss of all star mutants. For a lower bound on fixation, exterior resident attacks on the centre add at most $p(s^{-1}-1)$ to the relative drift, and exterior mutant attacks help. Taking $q=r^{-2}+A(p+1)/L$ makes the drift nonpositive for large fixed $A$. At the upper stopping boundary use \eqref{thermal}.

For an upper bound on fixation stop also at the first mutant copy out of the centre to a piece, assigning the test function value zero there. Until then the additional negative relative drift is at most $rp/D_s$ in magnitude when $e=1$. Take $q=r^{-2}-A(p+1)/L$ for nonnegative drift. Indeed the bracket at $q=r^{-2}$ is $O(1/L)$. In a fixed small neighbourhood of that point its derivative tends uniformly to $r-1/(rq^2)$ as $D_s\to\infty$. At $q=r^{-2}$ the limit is $-r(r^2-1)$, bounded away from zero on $J$, and $(L-j)/D_s$ is bounded below before stopping. Here $q,s\in(0,1)$ for sufficiently large $L$. To see the stopping inequalities explicitly, start from one mutant leaf. With the larger $q=q_+$, the stopped expectation is at most $q_+$ and dominates the probability of losing all star mutants first. With the smaller $q=q_-$, the stopped expectation is at least $q_-$, and at most the probability of global extinction plus $q_-^{\lceil L/2\rceil}$, because before the first transmission out of the star all exterior vertices remain resident. Hence
\[
  1-q_+-r^{-\lceil L/2\rceil}\le\rho_{\rm leaf}
  \le 1-q_-+q_-^{\lceil L/2\rceil}.
\]
Consequently $\rho_{\rm leaf}=1-r^{-2}+O((p+1)/L)$. The centre contributes $O(1)$ and $r(1-r^{-2}-b)=b$, which proves the assertion.
\end{proof}

\section{Forcing sign changes from the local estimate}\label{interpolation}

The idea is to keep the normalized advantage at a common small negative level at the knots of a grid. Strict concavity then lifts the midpoint of each interval above zero. At every new knot the upward jump of the derivative allows us to restore the desired level at the next knot using a positive weight. We use the knots only for this interpolation. All actual tests of the sign are a fixed fraction of a grid spacing away from them.

\subsection{Choosing the weights}
Fix $s<a<d<u$ in the interior of $J$. First choose $s,a$ close, then take $d-a$ sufficiently small. Write $h=(d-a)/k$ and $t_j=a+jh$ for $0\le j\le k$. We reserve one piece with threshold $s$, one with threshold $u$ and one at each $t_j$, $1\le j<k$. The target clique orders, divided by $n$, are $\lambda$, $B-\lambda-\sum w_j$, and $w_j$, respectively. The star has target leaf fraction $A$. We will choose the scale $\lambda>0$ to exhaust the prescribed number of vertices. Define
\begin{align}
 E_k(r)&=\frac{\log k}{nh}\{C_+(r)+C_-(r)\},\label{shift}\\
 F(r)&=A b(r)-B(r-1)+\lambda \Psi(r,s)+E_k(r)
       +\sum_{j=1}^{k-1} w_j \Psi(r,t_j).\label{interp}
\end{align}
We take $n\ge H k^3$ with $H$ a sufficiently large fixed constant. Thus $E_k=o(1)$ in $C^2$. Its role is to compensate for the harmonic sum of the corrections in \eqref{piece}.

Let $\lambda$ vary over a compact subinterval of $(0,\infty)$ and allow $0<D_0\le1$. Choose $A,B$ to make $F(a)=F(a+h)=-D_0\lambda h^2$ for this choice of $D_0$. The grid terms vanish there. The constant term $-B(r-1)$ includes all clique orders since they sum to $nB$ before rounding, while the response from the wheel at $u$ is zero on $[a,d]$. Subtract the two equations and divide the difference by $h$. In the limit the equations for $A/\lambda,B/\lambda$ become
\[
 A_0 b(a)-B_0(a-1)+\Psi(a,s)=0,\qquad A_0 b'(a)-B_0+\Psi_r(a,s)=0.
\]
Their solution is
\[
 A_0=\frac{(a-1)\Psi_r(a,s)-\Psi(a,s)}{b(a)-(a-1)b'(a)},\qquad
 B_0=A_0 b'(a)+\Psi_r(a,s).
\]
The denominator is $(a-1)^2/a^2>0$. As $s\uparrow a$, $A_0$ tends to a positive limit and $B_0\to a \Psi_r(a+,a)/(a-1)>1$, by \eqref{shape}. Fix $s$ close enough to have $A_0>0$ and $B_0>1$. After taking the first difference divided by $h$, the coefficient matrix has determinant $-(a-1)(a+h-1)/(a(a+h))$, with a nonzero limit. Since $\|E_k\|_{C^2}=O(k\log k/n)$ with $d-a$ fixed, the convergence of $A/\lambda,B/\lambda$ to $A_0,B_0$ is uniform for $D_0\in(0,1]$ and $H\ge1$ on the chosen compact range of $\lambda$.

Recursively choose $w_j$ to make $F(t_{j+1})=-D_0\lambda h^2$. Before adding the term $w_j \Psi(r,t_j)$, the partial function $F_{j-1}$ of \eqref{interp} with the sum ending at $j-1$ takes this value at $t_{j-1},t_j$. Its second derivative on $[t_{j-1},t_{j+1}]$, using the right derivative at the left endpoint, lies between $-C_1\lambda$ and $-c_1\lambda$ with $c_1>0$, as long as the preceding weights are positive and sum to at most $\lambda$. Indeed $\lambda \Psi_{rr}(r,s)\le-c\lambda$ in \eqref{shape}, $A b''<0$ and all previously added terms have nonpositive second derivatives. We can take $c_1=\min(c/2,1)$ since $\|E_k''\|_\infty=o(\lambda)$. A fixed upper bound on $A/\lambda$ gives $C_1$, also independent of $D_0$. Integrating the second derivative twice shows that $F_{j-1}(t_{j+1})-2F_{j-1}(t_j)+F_{j-1}(t_{j-1})$ lies between $-C_1\lambda h^2$ and $-c_1\lambda h^2$. Thus
\[
  w_j=\frac{-D_0\lambda h^2-F_{j-1}(t_{j+1})}{\Psi(t_{j+1},t_j)},\qquad c_2\lambda h\le w_j\le C_2\lambda h,
\]
since $\Psi(t_{j+1},t_j)\asymp h$. The constants can be fixed before shortening $d-a$. Choose this length so that $C_2(d-a)<\min(1,(B_0-1)/2)$. This closes the induction and leaves a positive fraction of order $\lambda$ for the inactive piece.

\subsection{Allocation and sign margins}
To make the total fraction exactly one, use
\[
 A+(1+\alpha(s))\lambda+(1+\alpha(u))(B-\lambda-\textstyle\sum w_j)
       +\sum(1+\alpha(t_j))w_j=1.
\]
Indeed the left side is continuous in $\lambda$ and bounded above and below by fixed positive multiples of $\lambda$. The preceding estimates hold uniformly on any fixed compact positive interval for all sufficiently large $k$, with the same limiting bounds. For example, for all sufficiently large $k$ the left side lies between $\lambda$ and $2(A_0+2B_0)\lambda$, by the bounds $A\le2A_0\lambda$, $B\le2B_0\lambda$ and $0<\alpha<1$. Use the compact interval with endpoints $1/[4(A_0+2B_0)]$ and $2$, and apply continuity. In particular $A$ and all fixed-piece fractions stay bounded away from zero. In particular $A\ge A_0/[8(A_0+2B_0)]$ for large $k$. Even after the rounding below we may take $c_*=A_0/[16(A_0+2B_0)]$ since $N\le n$. As \eqref{constants} shows, the functions in \eqref{shift} are independent of $c_*$.

On each open grid interval the final $F$ has the same second derivative bounds. Subtract its endpoint chord and compare with the quadratics of constant second derivative $-c_1\lambda$ and $-C_1\lambda$ that vanish at both ends. For $0<y<1$,
\[
 \frac{c_1}{2}y(1-y)
 \le \frac{F(t_j+yh)}{\lambda h^2}+D_0
 \le \frac{C_1}{2}y(1-y).
\]
Take $D_0=c_1/16$ and then $0<\eta<\min(1/4,D_0/C_1)$. At $y=\eta$ the sign is negative and at $y=1/2$ positive, with margins at least $D_0\lambda h^2/2$ and $D_0\lambda h^2$, respectively. Retain just the intervals contained in the middle third of $[a,d]$.

\subsection{Rounding and summing the errors}
For a target clique fraction $w$ and target threshold $t$ use the nearest integers to $nw$ and $nw\alpha(t)$ for the clique and cycle orders, respectively. Give the remaining vertices to the star, one as centre. Each wheel uses at most one vertex more or less than its target. Thus $L=nA+O(k)$, $p=k+1$, $N\gg n/k$, and the two fixed pieces have $N\asymp n$. Rounding preserves $3\le |U|<N$ for large $k$. Write $\widehat t$ for the realized threshold. We have $|\widehat t-t|=O(1/N)$ because $\alpha$ has a smooth inverse here. Each nominal distance $\delta_j=|r-t_j|$ at a retained test point is at least $\eta h$. Since $N^{-1}/h=O(k^2/n)=o(1)$, the realized distance is at least $\delta_j/2$ and has the same choice of sign. In particular
\[
 N|r-\widehat t_j|^2\gg (n/k)h^2\gg H.
\]
All constants in these comparisons are independent of $H\ge1$. We now require $H$ sufficiently large for Proposition~\ref{prop}. No estimate at $r=\widehat t$ is used. The two fixed thresholds lie in the interior of $J$ and stay a positive distance from the tests. All realized thresholds remain in $J$ for large $k$.

The main terms of \eqref{piece} change by $O(1)$ per piece under rounding, since $\Psi$ is Lipschitz jointly by the two smooth extensions up to the diagonal and continuity there. For a correction the change is at most
\[
 \frac{C}{N\delta_j}+\frac{C}{N\delta_j^2}=O(1).
\]
For each fixed piece the correction itself is bounded since the two fixed thresholds stay a positive distance away. On either side of a retained point $r=t_i+yh$, the distances to the nominal grid knots are $h(l+y)$ or $h(l+1-y)$ with $l$ consecutive integers starting at zero. Each side has $\asymp k$ terms and $y\in\{\eta,1/2\}$. Thus
\[
 \sum_{1\le j<k:\,\pm(r-t_j)>0}\frac{C_\pm(t_j)}{\delta_j}
 =\frac{C_\pm(r)}h\log k+O(k).
\]
In fact replacing $C_\pm(t_j)$ by $C_\pm(r)$ costs $O(1)$ per term and the remaining sum follows by integral comparison. This accounts for the sign and size of $E_k$ in \eqref{interp}. The remaining error from all pieces before division by $n$ is
\[
 O\left(k+\frac{k}{n}\sum_{j=1}^{k-1}\delta_j^{-3}\right)
 = O(k+k^4/n),
\]
because the sum of cubes of the reciprocal distances is $O(h^{-3})$. Lemma~\ref{star} contributes $O(k)$ more. The difference between the complete graph benchmark and $b(r)$ is $b(r)r^{-n}/(1-r^{-n})$. It follows that
\[
 r f_G(r)=F(r)+O(k/n+k^4/n^2+r^{-n}).
\]
Relative to $h^2$ the error is at most $C(H^{-1}+H^{-2})+o(1)$ with $C$ independent of $H$. Indeed $k^3/n\le1/H$ and $k^6/n^2\le1/H^2$. First choose $H$ large enough to keep the signs and then $k$ sufficiently large. The retained test points have strictly alternating signs in increasing order. By the rationality established in Section~\ref{intro}, $f_G$ has only finitely many zeros unless identically zero, which the signs exclude. Each consecutive pair of test points therefore gives a distinct sign-changing zero. There are at least $k/3-2$ retained intervals, hence at least $2k/3-5$ transitions in $\mathcal I$. Taking $k=\lfloor(n/H)^{1/3}\rfloor$ proves Theorem~\ref{thm} subject to Proposition~\ref{prop}.

\section{The clique estimate}\label{clique}

We now prove the uniform expansion used in the construction. We keep $d_i,\pi_i,q_i,z,Q$ from Section~\ref{wheel}. All mutants initially lie in one attached wheel. Here $r$ and $t$ may approach one another as $N$ increases. Denote the counts of mutant unmatched and matched clique vertices by $x_0,x_1$, and the cycle count by $\ell$. Set
\begin{align*}
 m&=x_0+x_1,\quad D=t\sum_i\pi_i/d_i^2=1-\tfrac34(t-1),\quad
 g=1/(tD),\\
 v&=\frac1D\sum_i x_i/d_i,\qquad w=m-v,\qquad
 I=3(t-1),\qquad \gamma=1+4/3-t .
\end{align*}
In particular $m\asymp v$ and $x_1=Iv+4w$. Let $\sigma=\ind_{\{r>t\}}$. Implicit differentiation of \eqref{root} gives $z=g\delta+O(\delta^2)$ for $r>t$. Define
\[
                  B_\sigma=\frac{(t-1)(\sigma-I)}{g}.
\]
The coordinate $v$ has zero drift under the linear rates at the threshold. At the same point the linear drift of $w$ is $-\gamma w$. This distinction will determine the singular correction.
In all the following estimates we impose $N\delta^2\ge K$ for a sufficiently large constant $K$ depending on the fixed interval and $c_*$. In particular $1/N\le\delta^2/K$, and $N$ can be made uniformly large by increasing $K$.

\begin{lemma}[Clique starts]\label{clique-est}
Starting with any set of $m_0$ clique mutants and no other mutants, the extinction probability is
\begin{equation}\label{cl-result}
 Q+\frac{B_\sigma v}{N\delta}
 +O\left((m_0+m_0^2)\left(\frac1N+\frac{1}{N^2\delta^3}\right)\right),
\end{equation}
where $Q,v$ are evaluated at the initial set.
\end{lemma}

\subsection{Rates and stopping rules}
\emph{Proof of Lemma~\ref{clique-est}.}

We give the estimates in detail because crude bounds on the duration of the process lose precision near the threshold. Write $j$ for the indicator of a mutant at the unique clique vertex incident to the bridge. The exact rates can depend on more than the two clique counts. Every drift calculation below is conditional on the full state. Let $h_1$ count the matching edges with both endpoints mutant and let $c_s$ indicate a mutant star centre. Write $S_M,S_R$ for the sums of reciprocal degrees over clique mutants and residents. The matched vertices and the bridge vertex have degree $N$. The remaining clique vertices have degree $N-1$. Thus
\[
 S_M=\frac{m}{N}+\frac{x_0-j}{N(N-1)},\qquad
 S_R=\frac{N-m}{N}+\frac{N\pi_0-1-x_0+j}{N(N-1)} .
\]
Write $b_i,e_i$ for rates of gains and losses of clique mutants of type $i$ with cycle and exterior held resident. Then
\begin{align*}
 b_i &=r(N\pi_i-x_i)S_M,\\
 e_i &=x_iS_R+\ind_{\{i=1\}}x_1/3+\ind_{\{i=0\}} j/(L+p).
\end{align*}
With the actual types, add $r(\ell-h_1)/3$ to $b_1$, subtract $h_1/3$ from $e_1$, add $r c_s(1-j)/(L+p)$ to $b_0$, and subtract $c_s j/(L+p)$ from $e_0$. In particular the changes only improve the clique for mutants. For the frozen rates,
\begin{equation}\label{rates}
 b_i=r\pi_i m-rm x_i/N+O(m/N),\qquad
 e_i=d_i x_i-mx_i/N+O(x_i/N).
\end{equation}
Only the centre terms need $c_*$ in these bounds. They have size at most $j/(c_* N)$ in the frozen rates. Up to the first outward mutant transmission from this piece, the centre is resident. In that case the total deviation of the actual clique rates from the frozen ones is $O(\ell)$. Write $\calL_f$ for the operator on clique counts with exterior and cycle held resident. Using $\sum\pi_i/d_i=1/t$ gives
\begin{equation}\label{vdrift}
 \calL_f v=(r-t)g m-\frac{j}{D(L+p)}+O((m^2+m)/N).
\end{equation}
The displayed bridge term is the exact contribution of the exterior to this frozen drift. The implicit constant in \eqref{vdrift} is independent of $c_*$. Only clique changes enter this identity. Their total rate with the other vertices resident is $O(m)$ and jump sizes of $v$ are bounded.

The internal cycle rates for increasing and decreasing $\ell$ are $re/3$ and $e/3$, where $e$ is the number of edges separating types on the cycle. In particular $e\ge2$ when $0<\ell<|U|$. Copies from the clique increase $\ell$ at rate $r(x_1-h_1)/N$ and decrease it at rate $(\ell-h_1)/N$.

Fix $1<a_1<\inf J$, choose a small constant $\beta>0$ and set $R=\beta N\delta$. Stop at the first of
\[
 m+\ell=0,\qquad v\ge R,\qquad \ell\ge \ell_*=\lceil A_*\log N\rceil,\qquad
 \text{a mutant copy to the centre}.
\]
Write $\tau$ for this time. As in Section~\ref{reference}, take $A_*$ large enough that the discarded path probability is $O(N^{-24})$, $a_1^{-\ell_*}\le N^{-12}$ and $(\inf J)^{-\ell_*/3}\le N^{-12}$. For all sufficiently large $N$, $\ell_*<|U|-1$. We can assume $0<v_0<R$. For $v_0=0$ the claim is exact. For $v_0\ge R$, $m_0\gg N\delta$ gives $m_0^2/N\gg N\delta^2$ and $v_0/(N\delta)=O(m_0^2/N)$, so the error in \eqref{cl-result} absorbs the assertion. Unless a different stopping time is specified, all rate inequalities for the occupation estimates refer to the actual chain strictly before $\tau$. The bridge event itself does not change local counts.

\subsection{A global bound on extinction}
In the subcritical case $\sigma=0$, $a_1^{-\ell}$ has nonpositive drift for $\ell<\ell_*$. In fact for $0<\ell<\ell_*$ its relative drift is at most a negative constant, since
\[
 \frac{\calL(a_1^{-\ell})}{a_1^{-\ell}}
 \le \tfrac e3\{r(a_1^{-1}-1)+a_1-1\}+(a_1-1)\ell/N\le-c .
\]
The omitted matching contribution from mutant parents is nonpositive, also when $\ell=0$. Stopping at absorption or at the cycle cutoff and using \eqref{thermal}, the extinction probability in any such state is at most $a_1^{-\ell}+N^{-12}$.

In the supercritical case take small fixed $\epsilon,\xi>0$ and put
\[
 u(v)=\int_0^v \xi\delta(1-y/(2R))_+\dd y,\qquad
 W=\exp(-u(v)-\epsilon x_1/N)a_1^{-\ell}.
\]
We claim $\calL W\le0$ for all clique counts and exterior configurations while $\ell<\ell_*$, and for $v<R$,
\begin{equation}\label{Wdrift}
 \calL W\le-c(\delta^2 m+\ind_{\{\ell>0\}})W .
\end{equation}
We first bound each contribution to the drift. The contribution of the internal cycle edges to $\calL W/W$ is bounded above by $-c\ind_{\{\ell>0\}}$ before the cycle boundary. The matching arrows into the cycle contribute
\[
 -\frac{r(1-a_1^{-1})(x_1-h_1)}{N}+
 \frac{(a_1-1)(\ell-h_1)}N
 \le -c' x_1/N+C\ell/N .
\]
The last term is absorbed by the internal cycle drift for large $N$. For changes of clique counts we can take the frozen rates, since replacing a resident source by a mutant can only lower the drift of this decreasing function. The exact rates give $\calL_f x_1\ge c_0 m-C_0 x_1$ uniformly, since $\pi_1$ is bounded away from zero. When $v\le 2R$ we have $\calL_f v\ge g\delta m/2$, by \eqref{vdrift} with $\beta$ small and $K$ large. In fact $m\le C\beta N\delta$ there, and the magnitude of the bridge term divided by $\delta m$ for $m>0$ is at most $C/(c_*N\delta)$.

The exponent $u$ has derivative in $[0,\xi\delta]$ with Lipschitz constant $\xi/(2\beta N)$, including across $2R$. For a clique jump let $b=-\Delta u-\epsilon\Delta x_1/N$. Then
\[
 e^b-1=-u'(v)\Delta v-\epsilon\Delta x_1/N+
 O\left(u'(v)^2+\frac{\xi}{\beta N}+\frac{\epsilon^2}{N^2}\right).
\]
Indeed $|\Delta u-u'(v)\Delta v|\le \xi|\Delta v|^2/(4\beta N)$, the jumps of $v$ are bounded and the Taylor remainder of the exponential is $O(b^2)$ for bounded $b$. Combining the contributions gives
\begin{align*}
 \frac{\calL W}{W}\le{}&
 -c''\ind_{\{\ell>0\}}-c'x_1/N
 -\frac{\epsilon}{N}(c_0 m-C_0 x_1)
 -\frac g2\delta m u'(v)\\
 &+C m\left(u'(v)^2+\frac{\xi}{\beta N}+\frac{\epsilon^2}{N^2}\right).
\end{align*}
When $v>2R$ the term involving $\calL_f v$ vanishes because $u'=0$. Choose $\epsilon C_0<c'/2$, choose $\beta$ sufficiently small, then choose $\xi$ so that $C\xi/\beta<c_0\epsilon/4$ and $C\xi<\inf g/4$. The fixed constant $A$ in the preliminary stopping argument below can be chosen before $\beta$. Impose also the upper bound on $\beta$ from that argument, and take $K$ large last. The resulting upper bound is nonpositive everywhere before the cycle boundary and gives \eqref{Wdrift} since $u'(v)\ge\xi\delta/2$ for $v<R$.

The factor $\exp(-\epsilon x_1/N)$ matters. If it is omitted, take $\ell=x_1=0$ and $x_0=\lceil 2RD\rceil$ with resident exterior. For small $\beta$ and large $N$ this state is feasible. Then $v\ge2R$ but $(x_0-1)/D<2R$. Every clique gain leaves the truncated exponent constant, whereas a loss raises $\exp(-u(v))$ strictly. No mutant can reproduce directly into the cycle. Thus the unmodified function would have strictly positive drift.

Stopping the modified function at absorption or $\ell=\ell_*$ and using \eqref{thermal} gives, even with mutants elsewhere in the graph,
\begin{equation}\label{global}
 \Prb(\ext\mid\text{current state})\le W+N^{-12}.
\end{equation}
This estimate is global in the clique count, which is essential when we apply it after reaching $v\ge R$ or crossing the bridge. In the subcritical case we continue to denote $a_1^{-\ell}$ by $W$.

\subsection{Occupation integrals and the bridge}
\paragraph{Supercritical case.}
We first show that the probability of stopping for any reason other than extinction is $O(\delta m_0)$. For this bound alone stop at the first of $m=0$, $v\ge R$ and the first mutant copy to the cycle or across the bridge. Assign the test function value zero on either kind of stopping copy. Use $Q$ with $z$ replaced by $z'=A\delta$ for large fixed $A$. Its relative drift from the linear rates $r\pi_i m,d_i x_i$ is
\[
 m z'\left(1-r\sum_i\pi_i/(d_i+z')\right)\ge c A^2\delta^2 m
\]
since the factor in parentheses equals
$-\delta/t+r z'\sum_i\pi_i/[d_i(d_i+z')]$.
Take $A$ large and then $J$ short enough to ensure $A\delta\le1$. The corrections to the linear rates cost at most $Cz'(m^2+m)/N+Cz'j/(L+p)$ by \eqref{rates}. The two types of stopping arrows have total rate $r(x_1+j)/N$. Since $v<R$, the combined cost divided by $\delta^2 m$ is at most
\[
 C_1 A\beta+\frac{C_2 A(1+c_*^{-1})}{N\delta}+\frac{C_3}{N\delta^2}
\]
with $C_1,C_2,C_3$ independent of $c_*$. With $\beta$ small and $K$ large the drift is nonnegative. At $v\ge R$ the test function is at most $\exp(-cN\delta^2)\le1/2$. Its initial deficit from one is $O(\delta m_0)$. At the preliminary stop the value is one on extinction and at most $1/2$ otherwise. Its expectation is at least the initial value, so the probability of a preliminary exit other than extinction is at most twice the initial deficit. Any nonextinction exit for $\tau$ requires such an exit at the preliminary stop. In particular $\E W_\tau\ge1-C\delta m_0$. Thus $\E[W_0-W_\tau]\le C\delta m_0$ since $W_0\le1$. From \eqref{Wdrift} we obtain
\begin{equation}\label{super-occ}
 \E\int_0^\tau mW\dd u\le C m_0/\delta,\qquad
 \E\int_0^\tau \ind_{\{\ell>0\}}W\dd u\le C m_0/(N\delta).
\end{equation}
For the second inequality apply the drift identity to $\ind_{\{\ell>0\}} W$. While $\ell>0$ its drift is at most $-c W$, including a possible jump to zero, and the only positive source at $\ell=0$ is at most $C mW/N$.

\paragraph{Subcritical case.}
Here $W=a_1^{-\ell}$. We have
\begin{align}
 \E\int_0^\tau mW\dd u&\le C m_0/\delta,\qquad
 \E\int_0^\tau \ind_{\{\ell>0\}}W\dd u\le C m_0/(N\delta),\label{sub-occ}\\
 \E[v_\tau^2 W_\tau]+\delta\E\int_0^\tau m^2 W\dd u
 &\le C(m_0^2+m_0/\delta).\label{moment}
\end{align}
For a proof, take $1<a_2<a_1$ and $Y=\ind_{\{\ell>0\}}a_2^{-\ell}$. As above $\calL Y\le-cY+C\ind_{\{\ell=0\}}m/N$. Also $\calL v\le-c\delta m+C\ell$ and $\calL v^2\le-c\delta m^2+C m+C\ell(v+1)$ by \eqref{vdrift} and the bounded jumps. As no jump changes both counts, the negative drift of $W$ for $\ell>0$ gives, for large fixed $A$,
\[
 \calL(vW+AY)\le-c'\delta mW,\qquad
 \calL(v^2W+AY)\le-c'\delta m^2W+C' mW.
\]
In the second bound use $C\ell v\le c v^2/2+C''\ell^2$ on $\{\ell>0\}$ and $\ell^2W\le C Y$. In the first, $A m/N$ at $\ell=0$ is absorbed by $\delta m$ for large $N$. Stopping the first inequality gives $\delta\E\int mW\le C v_0$, and stopping the inequality for $Y$ gives $\E\int Y\le C\E\int mW/N$, where all integrals run up to $\tau$. This proves \eqref{sub-occ} since $\ind_{\{\ell>0\}} W\le Y$. The second inequality gives \eqref{moment} after substitution of the first bound.

\paragraph{The bridge.}
In either case the unmatched bridge vertex is infected from the clique at rate at most $C m/N$ before $\tau$. If it is mutant its replacement rate is bounded below by a positive constant since $v<R$. Consequently
\[
 \calL(jW)\le-cjW+C mW/N,\qquad
 \E[W_\tau\ind_{\{\text{bridge exit}\}}]=
 \frac rN\E\int_0^\tau jW\dd u=O(m_0/N).
\]
When $j=1$, each loss of this vertex subtracts the post-jump $W$ from the increment used for $\calL W$. That value is at least the current $W$, with equality possible. When $j=0$ the post-gain value is at most the current one. Thus stopping the first inequality gives
$\E\int_0^\tau jW\dd u\le C(j_0+\E\int_0^\tau mW\dd u/N)\le C m_0$.
The second assertion now follows by integrating the rate of the stopping arrow, which leaves the local counts unchanged.

\subsection{The first correction}

The product $Q r^{-\ell}$ is harmonic for the linear clique rates and the internal cycle rates considered separately. The leading errors come from competition within the clique and transmission to the cycle. To cancel their leading terms we use a polynomial in $v,w$. At the threshold the linear drift of $v$ vanishes while $w$ has drift $-\gamma w$. This accounts for the factor $1/\delta$ in the linear term in $v$.
Put
\begin{align*}
 A_2&=\sigma(t-1)D/2,&
 A_0&=\{A_2/D-(1-\sigma)g B_\sigma-4(t-1)\}/\gamma,\\
 A_1&=\sigma(t-1)gD/\gamma,&
 P&=A_2v^2+B_\sigma v/\delta+A_0 w+A_1\delta vw,\\
 H_0&=Q r^{-\ell},&
 H&=H_0(1+P/N).
\end{align*}
We show
\begin{equation}\label{integrated}
 \E\int_0^\tau|\calL H|\dd u
 \le C(m_0+m_0^2)\left(\frac1N+\frac1{N^2\delta^3}\right).
\end{equation}

First freeze the cycle as resident for changes of clique counts, and in the drift of $r^{-\ell}$ keep only the rate $rx_1/N$ of cycle gains. These conventions are exact when $\ell=0$. The omitted effects when $\ell>0$ are estimated below. With the linear clique rates the relative drift of $Q$ is $m z(1-r\sum_i\pi_i/(d_i+z))$. This is zero by \eqref{root} when $r>t$. For $r<t$ it is zero because $z=0$ and $Q\equiv1$, even though $\Phi(0)=r/t<1$. From the quadratic terms of \eqref{rates} and the cycle gain term, the relative drift of $H_0$ multiplied by $N$ equals
\begin{align}
 &m\sum_i x_i z\left(\frac r{d_i+z}-\frac1{d_i}\right)
 -(r-1)x_1+O(zm)\notag\\
 &=J_0+O(\delta m+\sigma\delta^2 m^2),\qquad
 J_0=(t-1)(\sigma g\delta D m v-Iv-4w).\label{J0}
\end{align}

Let $\mathcal B$ act on functions of the two clique counts by the linear gain and loss rates multiplied by the corresponding ratios of new to old $Q$. Thus these rates are $r\pi_i q_i m$ and $(d_i+z)x_i$. Directly,
\begin{align*}
 \mathcal B v&=-\sigma z v-(1-\sigma)g\delta m,&
 \mathcal B w&=-\gamma w+O(\delta m),\\
 \mathcal B v^2&=2v\mathcal B v+(m+v)/D+O(\delta m),&
 \mathcal B(vw)&=-\gamma vw+O(m+\delta m^2).
\end{align*}
For the first identity use $\sum_i r\pi_i q_i/d_i=1$ when active. For the second, at $r=t$ the drift of $m$ is $(t-1)m-x_1/3=-\gamma w$. For the third, at $r=t$ the sum of squared jumps times rates is $D^{-2}\sum_i(t\pi_i m+d_i x_i)/d_i^2=(m+v)/D$. In the last identity the product of the two jumps is bounded. Here $\mathcal B v^2$ denotes $\mathcal B(v^2)$, with the same convention for other drifts. These formulas give
\begin{equation}\label{cancel}
 J_0+\mathcal B P=O(\delta m+\sigma\delta^2m^2).
\end{equation}
For an explicit check, the coefficients in $J_0+\mathcal B P$ outside the stated error, after substituting $m=v+w$, are
\[
\begin{array}{c|l}
 \text{term}&\text{coefficient}\\ \hline
 \delta v^2 &\sigma(t-1)gD-2\sigma g A_2\\
 \delta vw &\sigma(t-1)gD-\gamma A_1\\
 v &2A_2/D-gB_\sigma-(t-1)I\\
 w &A_2/D-(1-\sigma)gB_\sigma-\gamma A_0-4(t-1).
\end{array}
\]
Each is zero. In particular, replacing $z$ by $g\delta$ in the supercritical contribution $-z B_\sigma v/\delta$ costs $O(\delta m)$.

For clarity, write $P_*=\max|P(x')-P(x)|$ over one clique jump. Then
\[
 |P|\le C(\sigma m^2+m/\delta),\qquad
 P_*\le C(\sigma m+1/\delta).
\]
Using the product rule in the form
$\calL(H_0 P)=P\calL H_0+H_0\sum q(s,s') (H_0'/H_0)(P'-P)$,
the absolute drift of $H$ under the above conventions, divided by $H_0$, is bounded by a constant times
\begin{equation}\label{resid}
 \frac{\delta m+\sigma\delta^2m^2}{N}
 +\frac{(m+\sigma\delta m^2)|P|+(m^2+m)P_*}{N^2}.
\end{equation}
To see the second term, $|\calL H_0|/H_0\le C(m+\sigma\delta m^2)/N$ under these conventions. Multiplication by $|P|/N$ gives the first part of the numerator. Replacing the clique rates in the increment term by their linear parts costs at most $C(m^2+m)P_*/N^2$ by \eqref{rates}, since $q_i^{\pm1}$ are bounded. The remaining terms of order $1/N$ are controlled by \eqref{J0}--\eqref{cancel}.

Internal cycle changes have exactly zero drift on $r^{-\ell}$. Corrections to the assumed matching rates have size $O(\ell/N)$ for cycle changes and $O(\ell)$ for clique changes. Their total extra absolute drift is bounded by
\begin{equation}\label{residU}
 C H_0\ell\left[(z+1/N)(1+|P|/N)+P_*/N\right].
\end{equation}
This includes the protection against resident replacement of an already mutant matched clique vertex.

We detail the integration of the residuals. In the active case $z\asymp\delta$ and $Q\le\exp(-c\delta m)$. Since $u(v)\le \xi\delta v$, $a_1<\inf J$, and $\epsilon x_1/N\le\epsilon$, making $\xi$ small gives
\[
 H_0/W\le C\exp(-c_2\delta m-c_2\ell).
\]
For $s_1=\delta m$, the factors in the second numerator of \eqref{resid} satisfy
\[
 (m+\delta m^2)|P|+(m^2+m)P_*
 \le C m\delta^{-2}(1+s_1)^3.
\]
Also $\delta^2m^2=\delta m s_1$ and
$|P|/N\le C(s_1^2+s_1)/(N\delta^2)$.
Absorbing the polynomials in the exponential gives
\[
 |\calL H|
 \le C W\left[m\left(\frac{\delta}{N}+\frac{1}{N^2\delta^2}\right)
      +\delta\ind_{\{\ell>0\}}\right].
\]
Here $P_*/N\le C(1+s_1)/(N\delta)$ in \eqref{residU} and $1/(N\delta)\le\delta/K$. Integration by \eqref{super-occ} costs at most
$C m_0(1/N+1/(N^2\delta^3))$.

For $\sigma=0$, $Q=1$, $|P|/N=O(1)$ up to exit and $P_*\le C/\delta$. Using $(a_1/r)^\ell\ell\le C\ind_{\{\ell>0\}}$ gives
\[
 |\calL H|\le C W\left[\frac{\delta m}{N}+
   \frac{m^2+m}{N^2\delta}+\frac{\ind_{\{\ell>0\}}}{N\delta}\right].
\]
The three terms have integrated bounds, up to constant factors,
\[
 \frac{m_0}{N},\qquad
 \frac{m_0^2}{N^2\delta^2}+\frac{m_0}{N^2\delta^3},\qquad
 \frac{m_0}{N^2\delta^2},
\]
by \eqref{sub-occ}--\eqref{moment}. This proves \eqref{integrated} on both sides.

\paragraph{Boundary values.}
Write $p_\tau$ for actual extinction probability from the full configuration at $\tau$. The above bounds also give $|H_\tau|\le C W_\tau$, allowing a bounded overshoot of $R$, while $p_\tau\le W_\tau+N^{-12}$. We bound $\E|H_\tau-p_\tau|$ by partitioning over the exits.
\begin{itemize}
\item At extinction both values equal one. At $\ell=\ell_*$ both are $O(N^{-10})$ by taking $A_*$ large. A bridge exit contributes $O(m_0/N)$ by the bridge estimate.
\item At $v\ge R$ for $r>t$ we have $u(v)\ge u(R)=3\xi\beta N\delta^2/4$. The probability of this exit is $O(\delta m_0)$. With $x=N\delta^2$, use $\delta m_0 e^{-cx}=[m_0/(N^2\delta^3)]x^2e^{-cx}$. The contribution is $O(m_0/(N^2\delta^3)+N^{-12})$.
\item At $v\ge R$ for $r<t$, \eqref{moment} gives
$\E[W_\tau\ind_{\{v_\tau\ge R\}}]\le C(m_0^2+m_0/\delta)/R^2$. This is $O((m_0+m_0^2)/(N^2\delta^3))$.
\end{itemize}
Consequently $|\Prb(\ext)-H_{\rm initial}|\le\E|p_\tau-H_\tau|+\E\int_0^\tau|\calL H|\dd u$ has the asserted error. Finally, $|1-Q|\le C\delta m_0$ initially, so that replacing $QB_\sigma v/(N\delta)$ by $B_\sigma v/(N\delta)$ costs $O(m_0^2/N)$. The other terms in $QP/N$ cost $O((m_0+m_0^2)/N)$. This proves Lemma~\ref{clique-est}. \hfill$\square$

\section{The finite-size correction for cycle starts}\label{cycle}

The attachment has no effect on the leading term in the ideal experiment of Section~\ref{reference}. To recover the first correction we need a bound on the second moment of the number of clique mutants when the reference interval dies.

\begin{lemma}[Cycle starts]\label{cycle-est}
For a single starting mutant on $U$,
\begin{equation}\label{Uresult}
 \Prb(\ext)=\frac1r\left(1-R_1(z,r)+
 \frac{B_\sigma M_1(t)}{N\delta D}\right)
 +O\left(\frac1N+\frac1{N^2\delta^3}\right).
\end{equation}
\end{lemma}

\begin{proof}
We use the reference cycle, the ideal partners and the ordinary particles of Section~\ref{reference}. By \eqref{ref-hit}, only the paths ending at zero contribute beyond the allowed $O(1/N)$ error. We average over their auxiliary law, retaining the factor $1/r$. Here $r,t\in J$ and $N\delta^2\ge K$.

For the needed moment bound write $S=\sum_i X_i/d_i$ for ordinary counts $X_i$. Conditional on the interval and partner paths the drift of $S$ is
\[
 (r/t-1)M+(r/t)Y .
\]
The sum of squared jumps times rates is at most $C(M+Y)$, and $S\le M\le4S/3$. For an integer $b\ge1$ let $\tau_b$ be the first time $M$ reaches $b$ and put $V_b(u)=\E[S(u\wedge\tau_b)^2\mid Z,Y]$. Conditional on the paths, $T$ is fixed. For any small $\varepsilon>0$, the stopped generator gives, for almost every $0<u<T$,
\[
 V_b'(u)\le \left(\tfrac83\delta+\varepsilon\right)V_b(u)+C_\varepsilon(1+J_*)^2 .
\]
Indeed $2S(r/t-1)M\le (8/3)\delta S^2$, and the terms $CSY+CS$ are bounded by $\varepsilon S^2+C_\varepsilon(1+Y)^2$. Since $Y\le 1+J_*$ and $S(0)=0$, integration gives
\[
 V_b(u)\le C_\varepsilon(1+J_*)^2 T\exp\big((\tfrac83\delta+\varepsilon)T\big)
 \qquad(0\le u\le T).
\]
This bound holds for the unstopped conditional second moment by Fatou's lemma. Indeed the process is nonexplosive, since its birth rate is at most $r(M+1+J_*)$ with $J_*$ fixed under the conditioning, and deaths cannot outnumber births. Thus $\tau_b>T$ eventually almost surely.

Take $\theta_0=\min_r\theta(r)>0$ over an initial compact neighbourhood of $7/6$ in $(1,4/3)$. Choose $\varepsilon=\theta_0/8$ and restrict $\operatorname{diam}(J)\le3\theta_0/64$, so that $2(\tfrac83\delta+\varepsilon)\le\theta_0/2$. The exponential moment in Section~\ref{wheel}, the polynomial moments of $J_*,T$ and Cauchy--Schwarz now give
\begin{equation}\label{moment-blue}
 \E\left[(M(T)+Y(T))^2+\int_0^T(1+J_*+M(u))^2\dd u\right]\le C .
\end{equation}

The integral in \eqref{moment-blue} and \eqref{coupling} give an averaged discrepancy probability $O(N^{-1})$, since we may drop the pre-discrepancy indicator in the nonnegative integral for the continued ideal process. On agreement at time $T$, Lemma~\ref{clique-est} applies with $m_0=M(T)+Y(T)$. The average of its remainder is $O(1/N+1/(N^2\delta^3))$. On failure, replacing the actual extinction payoff by the bounded product $Q$ costs $O(1/N)$ in expectation. Since $v(x(T))\le C(M(T)+Y(T))$, the linear correction on failed paths is bounded in expectation by
\[
 \frac{C}{N\delta}\big(\E (M(T)+Y(T))^2\big)^{1/2}\Prb(\text{failure})^{1/2}
 =O\big(1/(N^{3/2}\delta)\big)=O(1/N).
\]
Here the discarded paths of Section~\ref{reference} may be included among the failures since their probability is $O(N^{-24})$. The ideal counts need not be realizable on failed paths. In particular all averages of the ideal process can now be taken without restrictions.

The mean of $Q$ is given by \eqref{ideal}. Applying the jump-rate formula up to $\tau_b\wedge T$ and then monotone convergence, the expected total absolute jump size of $S$ up to $T$ is bounded by $C\E\int_0^T(M+Y)\dd u<\infty$ by \eqref{moment-blue}. Thus the stopped first-moment identity passes to the limit by dominated convergence, both for the sum of the jumps and for the integrated drift. Using $Dv(x(T))=S(T)+Y(T)/d_1$ yields
\[
 D\,\E v(x(T))=\E\left[\int_0^T Y(u)\dd u+Y(T)/d_1\right]+O(\delta)
 =M_1(t)+O(\delta),
\]
since $|r/t-1|\le C\delta$, $\E\int_0^T(M+Y)\dd u$ is bounded by \eqref{moment-blue}, and $M_1(r)=M_1(t)+O(\delta)$. Here the term $Y(T)/d_1$ is the conditional mean of the partner occupation integral after $T$. Substituting these averages into \eqref{cl-result} with the path factor $1/r$ proves \eqref{Uresult}.
\end{proof}

\section{The slope and curvature}\label{end}

\emph{Proof of Proposition~\ref{prop}.} Sum Lemma~\ref{clique-est} over clique singletons, using $\sum_i\pi_i(1-q_i)=z/r$ and $\sum_i\pi_i/d_i=1/t$. For the cycle use Lemma~\ref{cycle-est}. With $\mathcal E=1+1/(N\delta^3)$ the two sums are
\begin{align*}
 r\sum_{i\in V}(\rho_i-b)&=N\{z-(r-1)\}-\frac{B_\sigma}{D\delta}\frac rt+O(\mathcal E),\\
 r\sum_{i\in U}(\rho_i-b)&=\alpha N R_1(z,r)-\frac{\alpha B_\sigma}{D\delta}M_1(t)+O(\mathcal E).
\end{align*}
In particular the singular correction in each sum is independent of the order $N$ except through the realized threshold. This gives \eqref{piece} with
\begin{equation}\label{constants}
 \Psi(r,t)=z+\alpha R_1(z,r),\qquad
 C_\pm(t)=-\frac{B_\sigma}{D}\big(1+\alpha M_1(t)\big),
\end{equation}
where $\sigma=1$ for $+$ and $0$ for $-$. In the correction we used $r/t=1+O(\delta)$. At $z=0$, $r=t$ the derivative of $\Phi$ in $z$ is $-D<0$. Hence the positive root extends smoothly to the diagonal by the implicit function theorem. Together with the one-sided smoothness of $R_1$ this gives the claimed regularity, and $\Psi$ vanishes below the threshold. In particular
\[
 C_+(t)+C_-(t)=-t(t-1)(1-6(t-1))(1+\alpha M_1(t)).
\]
This sum vanishes at $7/6$ but cannot be dropped on a fixed interval about $7/6$.

We prove \eqref{shape} at $r=t=7/6$ from the active side. We will use the bounds
\begin{equation}\label{M1}
 M_1(r)\ge\frac{3r^2}{2(3+r)(r-1)^2},\qquad M_1'(r)\le M_1(r)/r .
\end{equation}
For the first, the mean integrated size of the shrinking interval from one site is $3r/[2(r-1)^2]$. In fact the generator of its size applied to
\[
 \frac34\left(\frac{j^2}{r-1}+\frac{(r+1)j}{(r-1)^2}\right)
\]
is $-j$ for $j\ge1$, and stopping is justified by the exponential tails. For a fixed interval path the mean occupation probability $p_i$ in \eqref{paired} solves
\[
 p_i'=\frac r3 Z_i-\left(\frac43+\frac{r-1}3 Z_i\right)p_i .
\]
Integrating in time, using $p_i(0)=p_i(\infty)=0$ and $Z_i\le1$, gives
\[
 (3+r)\int_0^\infty p_i(u)\dd u\ge r\int_0^\infty Z_i(u)\dd u.
\]
Summing and using the mean integrated interval size proves the lower bound.

For the derivative bound, couple the shrinking intervals at $r_2>r_1$ with common endpoint growth and shrinkage clocks and additional shrinkages at $r_2$. The interval at $r_2$ stays contained in that at $r_1$ (keep an empty interval empty). At fixed $r$, inclusion of the occupation paths implies ordering of the $p_i$, since switching $Z_i$ from $0$ to $1$ increases the right side of the differential equation by $[r(1-p_i)+p_i]/3\ge0$. For a fixed path the formula
\[
 \frac{p_i(u)}r=\int_0^u\frac{Z_i(y)}3
 \exp\left(-\int_y^u\left[\tfrac43+\tfrac{r-1}3Z_i(v)\right]\dd v\right)\dd y
\]
is nonincreasing in $r$. Writing $p_i(r,Z)$ for the solution with path $Z$, the two comparisons give $p_i(r_2,Z_2)/r_2\le p_i(r_2,Z_1)/r_2\le p_i(r_1,Z_1)/r_1$ pointwise. Thus $M_1(r)/r$ is nonincreasing, proving \eqref{M1}.

At $r=t=7/6$ one has $\alpha=4/7$, $D=7/8$, and $z_r=g=48/49$. To bound $z_{rr}$ at fixed $t$, put $c_0=4/(3t)$ and use \eqref{root} in the form
\[
 r=\frac{(1+z)(4/3+z)}{c_0+z}
   =z+7/3-c_0-\frac{(c_0-1)(4/3-c_0)}{c_0+z}.
\]
Inverse differentiation gives
$z_{rr}=2g^3(c_0-1)(4/3-c_0)/c_0^3=576/16807<1/18$.
By \eqref{M1}, $M=M_1(t)\ge441/25>10$. Since $R_1(0,r)\equiv0$, both pure $r$ derivatives vanish there. Using $\E_t A_{\rm occ}^2\ge M^2$ gives
\begin{align*}
 \Psi_r&=g(1+\alpha M)>1/2,\\
 \Psi_{rr}&=(1+\alpha M)z_{rr}+
 \alpha\left(2g M_1'(t)-g^2\E_t A_{\rm occ}^2\right)\\
 &\le (1+\alpha M)/18+\alpha(2g M/t-g^2M^2)<0 .
\end{align*}
The quadratic upper bound in $M$ is negative at $M=10$ and decreasing for $M\ge10$. By one-sided continuity both bounds persist throughout a sufficiently small triangle. For clarity, the interval restrictions for the root, the test with $z'=A\delta$, the moment bound and the curvature are independent of $c_*$. In \eqref{rates}, the only error due to the exterior in the frozen clique is an extra $O(m/(c_*N))$ term. In the test with $z'=A\delta$ it costs $O(A\delta m/(c_*N))$, absorbed by increasing $K$ after $c_*$ is fixed. In the supercritical case the same choice ensures the positive drift of $v$ for $0<v\le2R$. The remaining uses of $c_*$ affect only constants and lower cutoffs in the estimates. Thus there is no dependence of the admitted interval on the eventual allocation of vertices. This completes the proofs of Proposition~\ref{prop} and Theorem~\ref{thm}. \hfill$\square$

\section*{Lean formalization}
Theorem~\ref{thm} and its consequences are formalized in Lean~4 as
\texttt{Moran.theorem1}, \texttt{Moran.extremal} and \texttt{Moran.unbounded}.
The \href{https://github.com/somuteja/mathematics/tree/adbd89fe98d572a03d99e244e33c015032cda19b/UnboundedTransitionsInTheMoranProcess}{formalization on GitHub (revision \texttt{adbd89f})}
includes a table matching the numbered results to their Lean declarations and instructions for checking the proofs.
Some formal proofs use different arguments from those given here.

\section*{AI disclosure}
The mathematical results in this paper were proved and formalized in Lean 4 by GPT 6.3 Astra.

\end{document}